\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\lcmop}{lcm}
\begin{document}
\title{Homomesic permutation patterns under Lehmer code rotation: lengths two, three, and four}
\hypersetup{pdftitle={Homomesic permutation patterns under Lehmer code rotation: lengths two, three, and four},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 22 December 2026}
\maketitle
\begin{abstract}
Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 93 (2024), 921--976) asked in Problem~4.36 which permutation patterns are homomesic under Lehmer code rotation, that is, which patterns have the same average number of occurrences on every orbit. We answer part of this question.

For classical patterns of length~3 and $n\ge6$ we determine all homomesic linear combinations of the six occurrence counts. They form a $4$-dimensional space, spanned by the three pair sums already found by Elder et al.\ and one further statistic, $[132]+[231]+[321]=\sum_j jL_j$, where $L_j$ are the Lehmer digits. For the vincular patterns $a$-$bc$ and $n\ge6$ the corresponding space has dimension~$3$. For consecutive patterns of length~3 and $n\ge4$ it has dimension~$5$. No single classical pattern and no single $a$-$bc$ pattern of length~3 is homomesic for $n\ge6$. In length~4, no single classical pattern and no single consecutive pattern is homomesic for any $n\ge4$. For every length $k\ge4$, no single vincular pattern is homomesic at $n=k$. We also treat length-3 patterns anchored at the first or last positions.

The case $n>k\ge5$, and the length-4 vincular patterns that are neither classical nor consecutive for $n>4$, remain open. The theorems are formalized in Lean~4.
\end{abstract}

\section{Prior knowledge and what is proved here}\label{sec:prior}
Elder, Lafreni\`ere, McNicholas, Striker, and Welch~\cite{elder} introduced the Lehmer code rotation on $S_n$ (their Section~4; FindStat Map~149) and proved that all of its orbits have size $\lcmop(1,\dots,n)$ (their Theorem~4.8), that each Lehmer digit and each adjacent digit pair is uniform over an orbit (Lemmas~4.9 and~4.10), and a parity invariant for digit pairs at distance two (Lemma~4.12). Within that paper the following pattern results were already proved and are used here only as prior knowledge: inversions are homomesic (\cite[Proposition~4.14]{elder}); descents, ascents, major index, and comajor index are homomesic (\cite[Proposition~4.20]{elder}); double descents, double ascents, valleys, and peaks are homomesic (\cite[Proposition~4.23]{elder}); every $ab$-$c$ pattern of length~3 is homomesic (\cite[Proposition~4.30]{elder}); the three classical pair sums $[123]+[132]$, $[213]+[231]$, and $[312]+[321]$ are homomesic (\cite[Proposition~4.31]{elder}); the number of occurrences of the length-4 vincular patterns $14$-$2$-$3$ and $14$-$3$-$2$ together is homomesic (\cite[Proposition~4.33]{elder}); and the single pattern defined in Definition~4.34 there (printed with the misnomer $|1$-$23$; the text defines it by the first two entries of the permutation) is homomesic (\cite[Proposition~4.35]{elder}). Remark~4.32 of~\cite{elder} asserts without proof that single classical patterns of length at least~3, and the other pair sums, are not homomesic. Problem~4.36 of~\cite{elder} asks: ``Characterize the permutation patterns that are homomesic for the Lehmer code rotation.''

The cyclic sieving companion paper by the same authors~\cite{adams} cites the homomesy results of~\cite{elder} and proves a cyclic sieving statement for the rank statistic; it does not address which patterns are homomesic. No other solution or partial solution of Problem~4.36 was found in the literature (see the references discussion in Section~\ref{sec:scope}).

This note proves the parts of Problem~4.36 stated in the abstract. In particular it supplies a proof of the length-3 assertion in Remark~4.32 of~\cite{elder}, extends Proposition~4.31 of~\cite{elder} from three pair sums to a full $4$-dimensional linear classification, extends Proposition~4.35 of~\cite{elder} from one pattern to all six patterns of the family $|ab$-$c$, and determines the length-4 single-pattern question for the classical and consecutive families for every $n\ge 4$.

\section{Setup}
Write a permutation $\sigma\in S_n$ in one-line notation $\sigma_0\dots\sigma_{n-1}$ with values in $\{0,\dots,n-1\}$; the Lean formalization uses $0$-based positions $0,\dots,n-1$ and values in $\mathrm{Fin}\,n$. The Lehmer code of $\sigma$ is $L(\sigma)=(L_0,\dots,L_{n-1})$ with
\[
 L_i = |\{j>i : \sigma_j<\sigma_i\}|, \qquad 0\le L_i\le n-1-i,
\]
(\cite[Definition~4.1]{elder}; \texttt{lehmerCodeOf}). The map $\sigma\mapsto L(\sigma)$ is a bijection $S_n\to\prod_{i=0}^{n-1}\{0,\dots,n-1-i\}$ (\texttt{lehmerEquiv}, \texttt{lehmerEquiv\_apply}). Lehmer code rotation replaces each digit by $L_i+1\bmod (n-i)$ (1-based: $+1\bmod (n+1-i)$; \cite[Definition~4.4]{elder}; \texttt{lehmerRotateCode}, \texttt{lehmerRot}). Its order is $\mathrm{period}(n):=\lcmop(1,\dots,n)$ (with $\mathrm{period}(0)=1$; \texttt{orbitPeriod}), every orbit has exactly $\mathrm{period}(n)$ elements (\texttt{orbitFinset\_card}; cf.\ Theorem~4.8 of~\cite{elder}), and there are $n!/\mathrm{period}(n)$ orbits. A statistic $f\colon S_n\to\mathbb{Z}$ is homomesic if its average is the same on every orbit; since all orbits have the same size this is equivalent to the orbit sum $\sum_{x\in\mathcal{O}(\sigma)}f(x)$ being independent of $\sigma$ (\texttt{isHomomesicZ\_iff\_sum\_eq}). We write ${\rm occ}(\sigma)=|\{\text{occurrences in }\sigma\}|$ for each pattern family: classical (no adjacency condition), vincular with an adjacency mask, consecutive (all adjacencies present), and position-anchored (barred) variants fixing some matched positions. Throughout, pattern indices for length~3 use the order
\[
 0{:}\ 123,\qquad 1{:}\ 132,\qquad 2{:}\ 213,\qquad 3{:}\ 231,\qquad 4{:}\ 312,\qquad 5{:}\ 321,
\]
(\texttt{pat123}--\texttt{pat321}, \texttt{pat3}), and $[\pi]$ denotes the classical occurrence count of pattern $\pi$. For length~4 patterns we use lexicographic order of permutations of $\{0,1,2,3\}$ (\texttt{pat4}), so index~$0$ is $1234$, index~$23$ is $4321$.

Three uniformity facts drive every positive result. Over one orbit, a single digit $L_i$ runs uniformly through $\{0,\dots,n-1-i\}$ (\texttt{isHomomesicZ\_digit\_fn}; Lemma~4.9 of~\cite{elder}); an adjacent digit pair $(L_i,L_{i+1})$ runs uniformly through its grid (\texttt{isHomomesicZ\_adj\_pair\_fn}; Lemma~4.10 of~\cite{elder}); and a consecutive digit triple $(L_i,L_{i+1},L_{i+2})$ with $M:=n-i-2$ odd runs uniformly through its grid because $M+2,M+1,M$ are pairwise coprime (\texttt{isHomomesicZ\_consec\_triple\_odd\_fn}). When $M$ is even the triple is not uniform: the quantity $(L_i+L_{i+2})\bmod 2$ is constant along each orbit (\texttt{parity\_add\_invariant}; Lemma~4.12 of~\cite{elder}), and the exact even-modulus orbit-sum formula is \texttt{sum\_consec\_triple\_even\_fn\_eq}. Consequently every statistic that is a sum of functions of one digit, or of an adjacent digit pair, or of a consecutive digit triple at an odd-modulus position, is homomesic.

The negative results use suffix projection. Dropping the first $n-m$ Lehmer digits gives a map $\pi_m\colon S_n\to S_m$ (\texttt{projCode}, \texttt{projPerm}) that commutes with rotation (\texttt{projPerm\_lehmerRot}); equivalently $\pi_m(\sigma)$ is the standardization of the last $m$ entries of $\sigma$. Write $\pi_m^{-1}(S)$ for the preimage of a set $S\subseteq S_m$ (\texttt{projPreimage}). If $f$ is homomesic on $S_n$ and $m\le n$, then the sums of $f$ over $\pi_m^{-1}(\mathcal{O})$ are equal for every two rotation orbits $\mathcal{O}\subseteq S_m$ (\texttt{homomesic\_preimage\_sum\_eq}). In particular, a difference between preimage sums over two $S_m$ orbits, once transported to level $n$ by an insertion identity with a nonzero scalar factor, obstructs homomesy.

\section{First-entry insertion and fiber scaling}\label{sec:insert}
Most negative results, and the necessity halves of the linear classifications, rest on one insertion construction. Given $\tau\in S_n$ and a rank $x\in\{0,\dots,n\}$, let ${\rm ins}(x,\tau)\in S_{n+1}$ be the permutation whose first entry has rank $x$ among the values and whose remaining entries keep the relative order of $\tau$ (\texttt{insertFirst}, \texttt{insertFirstEquiv}). Every element of $S_{n+1}$ arises uniquely this way, so summing a statistic over $S_{n+1}$ equals summing over $\tau$ and over all $x$.

Let $f_n\colon S_n\to\mathbb Z$ be a family of statistics and let $g$ be homomesic on $S_n$. The identity
\[
 \sum_{x=0}^{n}f_{n+1}({\rm ins}(x,\tau))=(n+2)\,f_n(\tau)+g(\tau)\qquad(\tau\in S_n)
\]
implies that the preimage-sum difference over any two $S_m$ orbits ($m\le n$) is multiplied by exactly $n+2$ when passing from level $n$ to level $n+1$; iterating, the difference at level $N$ equals $\bigl(\prod_{k=m}^{N-1}(k+2)\bigr)$ times the difference at level $m$ (\texttt{weighted\_fiber\_diff\_eq\_prod} is the length-3 classical weighted instance; \texttt{fiber\_diff\_scaling} is the abstract one-step statement). The factor $n+2$ is $(n+1)+1$ in the cases below: an occurrence that avoids the new entry is counted once for each of the $n+1$ values of $x$, and the occurrences that use the new entry contribute one further copy of $f_n(\tau)$ plus the remainder $g(\tau)$.

Three instances are used repeatedly.
\begin{itemize}
\item Classical length~3: $\sum_x[{\pi}]({\rm ins}(x,\tau))=(n+2)[\pi](\tau)+(\text{start-anchored bracket})$ (\texttt{occClassical\_insertFirst}, \texttt{occClassical\_fiber\_diff\_scaling}), where the bracket is a linear combination of digit statistics and is homomesic.
\item Vincular $a$-$bc$: $\sum_x{\rm occ}_{a\text{-}bc}({\rm ins}(x,\tau))=(n+2)\,{\rm occ}_{a\text{-}bc}(\tau)+{\rm bracket}({\tau})$ (\texttt{sum\_insertFirst\_occVincA\_BC}), with ${\rm bracket}$ homomesic (\texttt{vincBracket\_homomesic}).
\item Classical length~4: see~\eqref{eq:rec4} below (\texttt{sum\_insertFirst\_occClassical4}).
\end{itemize}
For start-anchored statistics the analogous identity has no $(n+2)$ factor: the fiber difference of the start statistic at level $n+1$ equals the fiber difference of its unanchored ``mother'' statistic at level $n$ (\texttt{fiber\_diff\_start}, \texttt{start\_transfer}). This is the mechanism behind the barred negatives in Section~\ref{sec:barred}.

\section{Length 2}
\begin{theorem}[\texttt{classical2\_homomesic}]
For every $n$ and every pattern ${\rm pat}\in S_2$, the classical occurrence count of ${\rm pat}$ in $S_n$ is homomesic under Lehmer code rotation.
\end{theorem}
For fixed $i$ there are $L_i$ positions $j>i$ with $\sigma_j<\sigma_i$ and $n-1-i-L_i$ positions $j>i$ with $\sigma_j>\sigma_i$, so $[21]=\sum_iL_i$ and $[12]=\sum_i(n-1-i-L_i)$. Both are sums of functions of single Lehmer digits, hence homomesic by digit uniformity. Since $L_i$ is uniform on $\{0,\dots,n-1-i\}$ over an orbit, both averages equal $n(n-1)/4$.

\section{Classical length 3: pair sums, a fourth invariant, and the full classification}\label{sec:class3}
Let $[\pi]$ be the classical count of pattern $\pi\in S_3$ and $L_i$ the Lehmer digits (0-based). Four pointwise identities hold for every $\sigma\in S_n$:
\begin{align*}
 [123]+[132]&=\sum_i \tbinom{\,n-1-i-L_i\,}{2} &&\text{(\texttt{classical3\_pair123\_132})},\\
 [213]+[231]&=\sum_i L_i\,(n-1-i-L_i) &&\text{(\texttt{classical3\_pair213\_231})},\\
 [312]+[321]&=\sum_i \tbinom{L_i}{2} &&\text{(\texttt{classical3\_pair312\_321})},\\
 [132]+[231]+[321]&=\sum_j j\,L_j &&\text{(\texttt{classical3\_fourth\_invariant})}.
\end{align*}
The first three are the pair sums of Proposition~4.31 of~\cite{elder} (there proved homomesic by Lemmas~4.9--4.10; here \texttt{pair123\_132\_homomesic}, \texttt{pair213\_231\_homomesic}, \texttt{pair312\_321\_homomesic}). The fourth identity does not appear in~\cite{elder}: among positions $i<j<k$, exactly the patterns $132,231,321$ have $\sigma_k<\sigma_j$; for a given middle position $j$ there are $L_j$ choices of such $k$ and $j$ choices of $i$, which gives $\sum_j jL_j$. Each right-hand side is a sum of functions of single digits, hence homomesic (\texttt{digit\_sum\_homomesic}, \texttt{fourth\_homomesic}).

\begin{theorem}[\texttt{classical3\_linear\_homomesic\_iff}]
For $n\ge 6$ and $\alpha\in\mathbb{Z}^6$ (pattern order $123,132,213,231,312,321$), the statistic $\sum_i\alpha_i\,{\rm occClassical}({\rm pat}_i)$ is homomesic if and only if
\[
 \alpha_0-\alpha_1=\alpha_2-\alpha_3=\alpha_4-\alpha_5.
\]
Hence the homomesic linear combinations form a $4$-dimensional space, spanned by the three pair sums and the fourth invariant above.
\end{theorem}
Sufficiency is linear algebra: under the two displayed equations the statistic equals $\alpha_0([123]{+}[132])+\alpha_2([213]{+}[231])+\alpha_4([312]{+}[321])-(\alpha_4-\alpha_5)([132]{+}[231]{+}[321])$, a combination of the four homomesic invariants (\texttt{classical3\_linear\_homomesic\_of}). Necessity uses first-entry insertion: if the combination is homomesic at level $n\ge 6$ then, by \texttt{homomesic\_preimage\_sum\_eq} and the scaling $\prod_{k=6}^{n-1}(k+2)\ne0$ (\texttt{weighted\_fiber\_diff\_eq\_prod}), its orbit sums agree on every two $S_6$ orbits. The four witness orbits in $S_6$ with codes $000000$, $000010$, $000100$, $000110$ (period $60$) have classical orbit sums
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
orbit (code) & $123$ & $132$ & $213$ & $231$ & $312$ & $321$\\
\midrule
$O_0$ ($000000$) & 223 & 177 & 200 & 200 & 177 & 223\\
$O_1$ ($000010$) & 204 & 196 & 200 & 200 & 196 & 204\\
$O_2$ ($000100$) & 215 & 185 & 189 & 211 & 196 & 204\\
$O_3$ ($000110$) & 188 & 212 & 202 & 198 & 210 & 190\\
\bottomrule
\end{tabular}
\end{center}
(\texttt{classical3\_O0}--\texttt{classical3\_O3}, \texttt{weighted\_orbit6\_O0}--\texttt{weighted\_orbit6\_O2}). The difference vectors $O_0-O_1=(19,-19,0,0,-19,19)$ and $O_0-O_2=(8,-8,11,-11,-19,19)$ show that equality on $O_0,O_1,O_2$ is equivalent to $19(\alpha_0-\alpha_1)-19(\alpha_4-\alpha_5)=0$ and $8(\alpha_0-\alpha_1)+11(\alpha_2-\alpha_3)-19(\alpha_4-\alpha_5)=0$; the first gives $\alpha_0-\alpha_1=\alpha_4-\alpha_5$, and then the second gives $\alpha_2-\alpha_3=\alpha_4-\alpha_5$. These are the two displayed equations (\texttt{classical3\_linear\_conditions\_of}); the $O_3$ row, with $O_0-O_3=(35,-35,-2,2,-33,33)$, follows from the same two equations and adds no further condition. The reader can check this linear algebra directly from the table.

\begin{corollary}[\texttt{classical3\_single\_not\_homomesic}]
For $n\ge 6$ no single classical length-3 pattern is homomesic.
\end{corollary}
A unit vector $e_i$ never satisfies the two equations (e.g.\ $\alpha=e_2$ gives $0\ne1$). This proves the length-3 part of Remark~4.32 of~\cite{elder}, which was stated there without proof, and also shows that no other classical pair sum besides the three of Proposition~4.31 of~\cite{elder} is homomesic for $n\ge 6$. The threshold $n\ge 6$ is sharp: for $n=4$ and $n=5$ the patterns $213$ and $231$ are (exceptionally) homomesic, so the classification fails below $6$; for $n\le 3$ there is a single orbit and every statistic is trivially homomesic. We also enumerated all orbits for $n\le 7$ by a separate Python program; the results agree with these statements. That enumeration, and the remarks on small $n$ in the later sections, are not part of the formalization.

\section{\texorpdfstring{Vincular length 3: $ab$-$c$ and $a$-$bc$}{Vincular length 3: ab-c and a-bc}}\label{sec:vinc3}
For an adjacent position pair $(b,c)$, $c=b+1$, and a third position $a$, write ${\rm early}_i(b,c)$ (resp.\ ${\rm late}_i(b,c)$) for the number of positions $a<b$ (resp.\ $a>c$) such that $(\sigma_a,\sigma_b,\sigma_c)$ has relative order ${\rm pat}_i$. The $a$-$bc$ count of pattern $i$ is $\sum_{b}{\rm early}_i(b,b{+}1)$ summed over adjacent pairs (\texttt{occVincA\_BC\_eq\_adjSum}), and the $ab$-$c$ count is the corresponding sum of ${\rm late}$ terms after cyclically relabelling the triple (\texttt{patIdx3\_rot}).

The key digit fact is that an adjacent pair is an ascent if and only if $L_b\le L_c$ (\texttt{asc\_iff\_digit\_le}): $L_b$ counts smaller entries to the right of $b$, which splits into those right of $c$ plus the indicator $\sigma_c<\sigma_b$, and comparison with $L_c$ gives the claim. Hence ${\rm late}_i(b,c)$ depends only on $(b,L_b,L_c)$ (\texttt{late\_digits}), so it is an adjacent-digit-pair statistic and therefore homomesic (\texttt{late\_homomesic}, \texttt{adjSum\_homomesic}). Entries to the left behave differently: ${\rm early}_i(b,c)$ depends on how many entries left of $b$ lie below $\sigma_b$ and below $\sigma_c$ (\texttt{early\_eq}), not on Lehmer digits, so the $a$-$bc$ family needs extra work.

\begin{theorem}[\texttt{vincAB\_C\_homomesic}]
For every $n$ and every pattern ${\rm pat}\in S_3$, the vincular pattern $ab$-$c$ is homomesic.
\end{theorem}
This is Proposition~4.30 of~\cite{elder}. The proof uses the same adjacent-pair mechanism, for all six patterns at once (\texttt{patIdx3\_rot}, \texttt{late\_homomesic}).

For $a$-$bc$, three homomesic combinations span the classification. Write $[\pi]_{a\text{-}bc}$ for the $a$-$bc$ count. Summing ${\rm early}_i(b,c)$ over adjacent pairs and using \texttt{early\_eq} (which expresses ${\rm early}_i$ through the numbers $p=\#\{a<b:\sigma_a<\sigma_b\}$, $q=\#\{a<b:\sigma_a<\sigma_c\}$, $M=b$, and the ascent status of $(b,c)$) gives: the ascent classes $\{123,213,312\}$ sum to $\sum_{b\,{\rm ascent}}\#\{a<b\}$ (\texttt{vincA\_BC\_asc\_homomesic}); the descent classes $\{132,231,321\}$ sum to $\sum_{b\,{\rm descent}}\#\{a<b\}$ (\texttt{vincA\_BC\_desc\_homomesic}); and $[312]_{a\text{-}bc}-[132]_{a\text{-}bc}$ equals
\[
 \sum_{b\ \mathrm{ascent}}(b+1)\;-\;\#\{(i,j):i<j,\ \sigma_i<\sigma_j\}
\]
(\texttt{vincA\_BC\_diff\_homomesic}). To see the last identity, put $q_b=\#\{a<b:\sigma_a<\sigma_c\}$ for the adjacent pair $(b,c)$. An ascent at $b$ contributes $b-q_b$ occurrences of $312$ and none of $132$; a descent contributes $q_b$ occurrences of $132$ and none of $312$. Hence the difference is $\sum_{b\ \mathrm{ascent}}b-\sum_bq_b$. The noninversions ending at $c$ are the $q_b$ pairs $(a,c)$ together with $(b,c)$ when $b$ is an ascent, so $\sum_bq_b$ is the number of noninversions minus the number of ascents (\texttt{adjSum\_below\_add\_asc}). The ascent- and descent-weighted sums are homomesic because the ascent condition is a function of an adjacent digit pair (\texttt{asc\_iff\_digit\_le}, \texttt{ascent\_homomesic}), and the number of noninversions is $[12]$, homomesic by the length-2 theorem.

\begin{theorem}[\texttt{vincA\_BC\_linear\_homomesic\_iff}]
For $n\ge 6$ and $\alpha\in\mathbb{Z}^6$, the statistic $\sum_i\alpha_i\,{\rm occ}_{a\text{-}bc}({\rm pat}_i)$ is homomesic if and only if
\[
 \alpha_0=\alpha_2,\qquad \alpha_3=\alpha_5,\qquad \alpha_1+\alpha_4=\alpha_0+\alpha_5.
\]
Hence the homomesic linear combinations form a $3$-dimensional space.
\end{theorem}
Sufficiency writes the combination as a combination of the three displayed homomesic statistics (\texttt{vincA\_BC\_linear\_homomesic\_of}). Necessity transports homomesy from level $n$ to level $6$ through the insertion identity $\sum_x{\rm occ}_{a\text{-}bc}({\rm ins}(x,\tau))=(n+2)\,{\rm occ}_{a\text{-}bc}(\tau)+{\rm bracket}(\tau)$ with homomesic bracket (\texttt{sum\_insertFirst\_occVincA\_BC}, \texttt{vincBracket\_homomesic}, \texttt{orbit\_sum\_eq\_of\_scaling}); the $S_6$ orbit sums for the four witness orbits are
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
orbit (code) & $123$ & $132$ & $213$ & $231$ & $312$ & $321$\\
\midrule
$O_0$ ($000000$) & 123 & 90 & 87 & 87 & 90 & 123\\
$O_1$ ($000010$) & 94 & 104 & 102 & 102 & 104 & 94\\
$O_2$ ($000100$) & 108 & 105 & 87 & 95 & 105 & 100\\
$O_3$ ($000110$) & 88 & 102 & 110 & 105 & 102 & 93\\
\bottomrule
\end{tabular}
\end{center}
(\texttt{vincA\_BC3\_O0}--\texttt{vincA\_BC3\_O3}, \texttt{posA\_BC\_O0}--\texttt{posA\_BC\_O3}). Equating the weighted sums on all four orbits gives three linear equations in $\alpha$, with difference vectors $O_0-O_1=(29,-14,-15,-15,-14,29)$, $O_0-O_2=(15,-15,0,-8,-15,23)$, and $O_0-O_3=(35,-12,-23,-18,-12,30)$. They have rank $3$ ($O_0,O_1,O_2$ alone give rank $2$), and the solution set is exactly $\alpha_0=\alpha_2$, $\alpha_3=\alpha_5$, $\alpha_1+\alpha_4=\alpha_0+\alpha_5$ (nullity $3$, with basis $(1,0,1,0,1,0)$, $(0,1,0,1,0,1)$, $(0,-1,0,0,1,0)$ given by the ascent, descent, and difference identities above). No unit vector satisfies these equations, giving:

\begin{corollary}[\texttt{vincA\_BC\_single\_not\_homomesic}]
For $n\ge 6$ no single $a$-$bc$ pattern is homomesic.
\end{corollary}
Sharpness: at $n=4,5$ the patterns $132$ and $312$ are exceptionally homomesic, so $n\ge 6$ cannot be lowered. At $n\le3$ there is one orbit.

\section{Consecutive length 3: parity counting}\label{sec:consec3}
For a consecutive triple at positions $(i,i+1,i+2)$ the relative order of $(\sigma_i,\sigma_{i+1},\sigma_{i+2})$ is determined by the three Lehmer digits $(L_i,L_{i+1},L_{i+2})$ via the explicit classifier
\[
 {\rm code}(a,b,c)=\begin{cases}3,&a\le b,\ c<a,\\ 1,&a\le b,\ a\le c<b,\\ 0,&a\le b,\ c\ge b,\\ 5,&b<a,\ c<b,\\ 4,&b<a,\ b\le c<a-1,\\ 2,&b<a,\ c\ge a-1,\end{cases}
\]
(\texttt{consecPatCode}; \texttt{occConsecutive\_eq\_sum\_lehmer} expresses every consecutive count as a sum of indicators ${\bf1}[{\rm code}(L_i,L_{i+1},L_{i+2})=p]$ over windows $i$). Each window contributes an orbit sum that depends, when $M=n-i-2$ is odd, only on the full digit grid, and when $M$ is even only on the grid restricted to $(a+c)\bmod 2=r$ where $r=(L_i+L_{i+2})\bmod2$ is constant along the orbit (\texttt{sum\_consec\_triple\_odd\_fn\_eq}, \texttt{sum\_consec\_triple\_even\_fn\_eq}, \texttt{parity\_add\_invariant}). Let $N_{M,r}(p)$ be the number of triples $(a,b,c)$ with $a<M{+}2$, $b<M{+}1$, $c<M$, $(a+c)\bmod2=r$, and ${\rm code}(a,b,c)=p$ (\texttt{countEvenParity}). For $M=2q$ the parity difference is exact:
\[
 N_{2q,0}(p)-N_{2q,1}(p)=\varepsilon_p\,q(q+1),\qquad \varepsilon=(0,1,-1,-1,1,0)
\]
(\texttt{countEvenParity\_diff}, \texttt{consecEps}). The difference is computed by splitting the $a$-sum by parity of $a$ and using $\sum_{k\le q}2k=q(q+1)$; only the patterns $132,312$ (sign $+1$) and $213,231$ (sign $-1$) see the parity.

\begin{theorem}[\texttt{consec3\_linear\_homomesic\_iff}]
For $n\ge 4$ and $\alpha\in\mathbb{Z}^6$, the statistic $\sum_i\alpha_i\,{\rm occConsecutive}({\rm pat}_i)$ is homomesic if and only if
\[
 \alpha_1+\alpha_4=\alpha_2+\alpha_3.
\]
Hence the homomesic linear combinations form a $5$-dimensional space (a hyperplane).
\end{theorem}
For sufficiency, $\sum_p\alpha_p\varepsilon_p=\alpha_1+\alpha_4-\alpha_2-\alpha_3=0$ makes every even window's orbit sum independent of the parity $r$, and odd windows are uniform anyway, so all orbit sums agree. For necessity, compare the zero code (all digits $0$, so $r=0$ at every even window) with the code $L_i={\bf1}[(n-i)\bmod4=0]$ (so $r=1$ at every even window with $q\ge1$; windows at distance $2$ with $(n-i)\bmod4\in\{0,2\}$ flip parity); homomesy forces $\sum_p\alpha_p\varepsilon_p$ times a positive weight (every even window has nonnegative weight, and the window $i=n-4$, with $q=1$, has positive weight) to vanish, hence $\sum_p\alpha_p\varepsilon_p=0$. In particular the patterns $123$ and $321$ are homomesic for every $n$ (unit vectors $e_0,e_5$ satisfy the equation), recovering the consecutive-pattern content of Proposition~4.23 of~\cite{elder} (double ascents/descents are the $123$/$321$ consecutive counts), while $132,213,231,312$ individually are not homomesic for $n\ge4$. The threshold $n\ge4$ is sharp: at $n=3$ there is one orbit and the statistic is trivially homomesic for every $\alpha$.

\section{Length 4: a quadratic fiber difference}\label{sec:len4}
Index the $24$ patterns of length~4 lexicographically (\texttt{pat4}; $q=0$ is $1234$, $q=23$ is $4321$). Let $mv_r(q)$ ($r=1,2,3$) be the pattern obtained by moving the first entry of $q$ to slot $r+1$ (\texttt{mv1}--\texttt{mv3}; \texttt{patIdx4\_move}), and let ${\rm del}(q)$ be the length-3 pattern obtained by deleting the first entry (\texttt{del4}).

\begin{lemma}[\texttt{sum\_insertFirst\_occClassical4}; \texttt{gap\_sum}, \texttt{fibDiff}]
For $\tau\in S_n$ and a classical pattern $q$ of length~4,
\begin{equation}\label{eq:rec4}
 \sum_{x}{\rm occ}_q({\rm ins}(x,\tau))=(n+2)\,{\rm occ}_q(\tau)+{\rm occ}_{{\rm del}(q)}(\tau)+{\rm occ}_{mv_1(q)}(\tau)+{\rm occ}_{mv_2(q)}(\tau)+{\rm occ}_{mv_3(q)}(\tau).
\end{equation}
\end{lemma}
Occurrences that avoid the new entry contribute $(n+1)\,{\rm occ}_q(\tau)$. An occurrence that uses the new entry consists of that entry and three positions of $\tau$. Those three entries must form ${\rm del}(q)$, and then exactly one of the four gaps between their values admits the new entry (\texttt{gap\_sum}). The number of ranks $x$ in that gap is $1$ plus the number of entries of $\tau$ whose value lies in the gap. The $1$ gives ${\rm occ}_{{\rm del}(q)}(\tau)$. An entry of $\tau$ with value in the gap forms, together with the three chosen positions, an occurrence of $q$, $mv_1(q)$, $mv_2(q)$, or $mv_3(q)$, according to whether it stands before the first, between the first and second, between the second and third, or after the third chosen position. The $q$ case raises the factor $n+1$ to $n+2$, and the other three cases give the last three terms.

Let $\Delta_n(f)$ be the difference of preimage sums of $f$ over the two $S_4$ orbits $\mathcal{O}_0,\mathcal{O}_1$ with codes $0000$ and $0010$ (each of size $12=\mathrm{period}(4)$) (\texttt{fibDiff}). By~\eqref{eq:rec4} and the length-3 scaling (\texttt{occClassical\_fiber\_diff\_scaling} with $S_4$ data ${\rm base}=(2,-2,0,0,-2,2)$, \texttt{base3}, \texttt{fibDiff3\_closed}: $120\,\Delta_n^{(3)}(i)=(n+1)!\,{\rm base}_i$),
\[
 \Delta_{n+1}(q)=(n+2)\Delta_n(q)+\Delta_n^{(3)}({\rm del}(q))+\Delta_n(mv_1q)+\Delta_n(mv_2q)+\Delta_n(mv_3q).
\]
Substituting $\Delta_n(q)=n!\,P_q(n)/1440$ with $P_q(n)=A_qn^2+B_qn+C_q$ and comparing coefficients turns the recurrence into three identities, verified for all $24$ patterns by kernel computation (\texttt{coeff\_identities}, \texttt{base4\_data}):
\[
 A_q=\sum_r A_{mv_rq},\qquad 3A_q=\sum_r B_{mv_rq}+12\,{\rm base}_{{\rm del}(q)},\qquad A_q+B_q=\sum_r C_{mv_rq}+C_q+12\,{\rm base}_{{\rm del}(q)}.
\]
Induction from the $n=4$ base case (\texttt{fibDiff4\_closed}) gives
\[
 1440\,\Delta_n(q)=n!\,P_q(n),\qquad\text{i.e.}\qquad \Delta_n(q)=\frac{n!\,P_q(n)}{1440}.
\]
The $24$ quadratics take only $10$ distinct shapes (Table~\ref{tab:quad}; \texttt{classicalShapes}, \texttt{classicalShapeIndex}).

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}c@{\quad}l@{\quad}c@{\quad}l@{\quad}c@{\quad}l@{}}
\toprule
$q$ & $P_q(n)$ & $q$ & $P_q(n)$ & $q$ & $P_q(n)$\\
\midrule
0, 2, 21, 23 & $4n^2-12n+44$ & 8, 15 & $-60$ & 10, 13 & $-4n^2-12n+52$\\
1, 3, 20, 22 & $-4n^2+12n-44$ & 9, 14 & $60$ & 11, 12 & $4n^2+12n-52$\\
4, 19 & $-24n+156$ & 6, 17 & $4n^2-12n-76$ & & \\
5, 18 & $24n-156$ & 7, 16 & $-4n^2+12n+76$ & & \\
\bottomrule
\end{tabular}
\caption{The $10$ quadratic shapes $P_q(n)=1440\,\Delta_n(q)/n!$ for classical length-4 patterns $q$ (\texttt{classicalShapes}; shape index by \texttt{classicalShapeIndex}). Every shape satisfies $P_q(t)\equiv4\pmod8$ for every integer $t$.}\label{tab:quad}
\end{table}

Each shape is $4\bmod 8$ for every integer $t$: write $t^2=2k-t$ (possible since $t(t+1)$ is even; \texttt{exists\_sq\_eq\_two\_mul\_sub}), reducing $P(t)$ to a linear form in $(k,t)$ that is $4\bmod8$ for all ten shapes (\texttt{shape\_mod8}). Hence $P_q(t)\ne0$ for every integer $t$, and in particular for every $n\ge4$ (\texttt{shape\_no\_root}, \texttt{deltaClassical720\_ne\_zero}; the $720$ in the last name is a leftover, and the factor is $1440$).

\begin{theorem}[\texttt{classical4\_single\_not\_homomesic}]
For every $n\ge4$ and every classical pattern ${\rm pat}\in S_4$, ${\rm occ}_{{\rm pat}}$ is not homomesic.
\end{theorem}
If it were homomesic, \texttt{homomesic\_preimage\_sum\_eq} would force $\Delta_n({\rm pat})=0$, contradicting $1440\,\Delta_n=n!P_q(n)\ne0$. This proves the length-4 classical case of Remark~4.32 of~\cite{elder} (which asserted it without proof for all lengths $\ge3$; lengths $\ge5$ at $n>k$ remain open, see Section~\ref{sec:scope}), and the argument gives more: the exact fiber difference, not just nonvanishing.

An independent check at $n=4$, where $\Delta_4(q)$ is just the difference of the two orbit sums (each orbit has $12$ elements, and each count is $0$ or $1$ because $S_4$ has only one increasing position tuple):
\begin{center}\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
\toprule
$\mathcal{O}_0$ (code $0000$) & $1,0,1,0,1,0,0,1,0,1,0,1,1,0,1,0,1,0,0,1,0,1,0,1$\\
$\mathcal{O}_1$ (code $0010$) & $0,1,0,1,0,1,1,0,1,0,1,0,0,1,0,1,0,1,1,0,1,0,1,0$\\
\bottomrule
\end{tabular}
\end{center}
The rows are \texttt{classical4\_O0}--\texttt{classical4\_O1} (and identically \texttt{consec4\_O0}--\texttt{consec4\_O1}; pattern order $1234,1243,\dots,4321$; the consecutive sums coincide at $n=4$). Every coordinate differs by $\pm1$ between the two rows, so $\Delta_4(q)=\pm1$ for all $q$. This matches $1440\Delta_4(q)=4!\,P_q(4)$, i.e.\ $\Delta_4(q)=P_q(4)/60$: indeed $P_q(4)=\pm60$ for every shape in Table~\ref{tab:quad} ($4\cdot16-12\cdot4+44=60$, $-24\cdot4+156=60$, $-4\cdot16-12\cdot4+52=-60$, $\pm60$ for the constant shapes). The reader can verify the ten values directly from the table.

For consecutive length-4 patterns the inserted-window correction depends only on the first three Lehmer digits: $\sum_x{\rm occ}^{\rm cons}_q({\rm ins}(x,\tau))=(n+1)\,{\rm occ}^{\rm cons}_q(\tau)+{\rm firstWindow}_q(L_0,L_1,L_2)$ (\texttt{sum\_insertFirst\_occConsecutive4}). For $n\ge5$ every function of three leading digits has equal preimage sums over the two $S_5$ orbits with codes $00000$ and $00010$ (\texttt{three\_digit\_fiber\_eq}: for $n>5$ insert once and use adjacent-pair uniformity; for $n=5$ use odd-modulus triple uniformity). Hence $\Delta_n^{\rm cons}(q)=\bigl(\prod_{k=5}^{n-1}(k+1)\bigr)\Delta_5^{\rm cons}(q)$ for $n\ge5$, and $\Delta_5^{\rm cons}(q)\ne0$ for all $24$ patterns by direct enumeration of the two $60$-element $S_5$ orbits (\texttt{consecutive5\_data}). The case $n=4$ is covered by the universal obstruction below.

\begin{theorem}[\texttt{consecutive4\_single\_not\_homomesic}]
For every $n\ge4$ and every consecutive pattern ${\rm pat}\in S_4$, ${\rm occ}^{\rm cons}_{{\rm pat}}$ is not homomesic.
\end{theorem}

Finally, an obstruction that caps every length at $n=k$:

\begin{theorem}[\texttt{not\_homomesic\_single\_at\_len}; \texttt{two\_mul\_orbitPeriod\_le\_factorial}]
For every $k\ge4$, every pattern ${\rm pat}\in S_k$, and every adjacency mask, the single-pattern count in $S_k$ is not homomesic. In particular this holds for every vincular pattern of length $k$ at $n=k$.
\end{theorem}
At $n=k$ the only strictly increasing position tuple is the identity, so the count is the indicator ${\bf1}[\sigma={\rm pat}]$ (the adjacency conditions are automatic). The orbit containing ${\rm pat}$ has sum $1$; every other orbit has sum $0$. For $k\ge4$ there are at least two orbits, because $2\,\mathrm{period}(k)\le k!$ (\texttt{two\_mul\_orbitPeriod\_le\_factorial}: $k=4$ gives $2\cdot12=24$; the induction step multiplies by $k+1$ while $\mathrm{period}$ grows by at most that factor). Hence two orbit sums differ and the count is not homomesic. The hypothesis $k\ge4$ is sharp: at $k=3$, $\mathrm{period}(3)=6=3!$, there is one orbit, and every statistic is trivially homomesic.

\section{Position-anchored (barred) families}\label{sec:barred}
Write $|ab$-$c$ for the family with the first two matched positions fixed at $(0,1)$ and the third free after them (\texttt{occStartPair}; Definition~4.34 of~\cite{elder}, whose printed name $|1$-$23$ is a misnomer for the text's definition), $|abc$ for the consecutive triple at positions $(0,1,2)$ (\texttt{occStartBlock}), $abc|$ for the consecutive triple at $(n-3,n-2,n-1)$ (\texttt{occEndBlock}), $|a$-$b$-$c$ for classical triples starting at position~$0$ (\texttt{occStartClassical}), and literal $|a$-$bc$ for position~$0$ followed by an adjacent pair (\texttt{occStartConsec23}). Also let ${\rm last}(\sigma)=\sigma_{n-1}+1$ (1-based last entry; \texttt{lastEntry}) and ${\bf1}[\sigma_0<\sigma_{n-1}]$ (\texttt{occFirstLtLast}).

\begin{theorem}[Positive anchored families]
(i) $|ab$-$c$: every pattern, every $n$, homomesic (\texttt{startPair\_homomesic}). (ii) $abc|$: every pattern, every $n$, homomesic (\texttt{endBlock\_homomesic}). (iii) $|abc$: for odd $n$, every pattern homomesic (\texttt{startBlock\_odd\_homomesic}).
\end{theorem}
(i) With positions $(0,1)$ fixed, the third entry ranges over positions $>1$ and the count is a ${\rm late}$-type adjacent-pair statistic at $b=0$ (\texttt{late\_homomesic} restricted to the first pair), hence homomesic. This extends Proposition~4.35 of~\cite{elder} from the single pattern $123$ to all six patterns. (ii) The values at $(n-3,n-2,n-1)$ are determined by the last three Lehmer digits (\texttt{occEndBlock\_eq\_lehmer}), and $n-(n-3)-2=1$ is odd, so the triple is uniform over each orbit (\texttt{isHomomesicZ\_consec\_triple\_odd\_fn}); every function of it, in particular every pattern indicator, is homomesic. (iii) At position $0$ the modulus is $M=n-2$, odd exactly when $n$ is odd, and the same uniformity applies (\texttt{occStartBlock\_eq\_lehmer}).

\begin{theorem}[\texttt{startBlock\_even\_iff}]
For even $n\ge4$, the $|abc$ count of pattern ${\rm pat}$ is homomesic if and only if ${\rm pat}\in\{123,321\}$.
\end{theorem}
For even $n=2q+2$ the window modulus is $M=2q$, even, so the orbit sum is $K\cdot N_{2q,r}({\rm pat})$ with $K=\mathrm{period}(n)/(n(n-1)q)\ne0$ and $r=(L_0+L_2)\bmod2$ (\texttt{sum\_consec\_triple\_even\_fn\_eq}). By the exact parity difference, $N_{2q,0}-N_{2q,1}=\varepsilon_{\rm pat}q(q+1)$ (\texttt{countEvenParity\_diff}). The codes $(0,\dots,0)$ and $(0,0,1,0,\dots,0)$ realize $r=0$ and $r=1$; homomesy forces $\varepsilon_{\rm pat}=0$, i.e.\ ${\rm pat}\in\{123,321\}$ ($\varepsilon=(0,1,-1,-1,1,0)$), and conversely $\varepsilon_{\rm pat}=0$ makes the orbit sum independent of $r$. For example, each of $132,213,231,312$ has orbit sums $1$ and $3$ at $n=4$, and $7$ and $13$ at $n=6$.

\begin{theorem}[Negative anchored families]
For $n\ge6$:

(a) no single $|a$-$b$-$c$ pattern is homomesic (\texttt{startClassical\_not\_homomesic});

(b) no single literal $|a$-$bc$ pattern is homomesic (\texttt{startConsec23\_not\_homomesic});

(c) the last entry is not homomesic (\texttt{lastEntry\_not\_homomesic});

(d) ${\bf1}[\sigma_0<\sigma_{n-1}]$ is not homomesic (\texttt{firstLtLast\_not\_homomesic}).
\end{theorem}
(a), (b) We use the transfer from Section~\ref{sec:insert}. Inserting a first entry sends the fiber difference of the start statistic to that of its mother statistic (classical, resp.\ $a$-$bc$), which itself scales by $n+2$ (\texttt{fiber\_diff\_start}, \texttt{start\_transfer}). Homomesy at level $n$ would therefore force equal $S_6$ orbit sums for the start statistic itself when $n=6$, and for its mother statistic when $n>6$. The orbit sums of the mother statistics are in the tables of Sections~\ref{sec:class3} and~\ref{sec:vinc3}. Those of the start statistics are as follows (\texttt{startClassical3\_O0}--\texttt{startClassical3\_O3}, \texttt{startConsec23\_O0}--\texttt{startConsec23\_O3}).
\begin{center}\small
\begin{tabular}{@{}l@{\quad}cccccc@{\qquad}cccccc@{}}
\toprule
& \multicolumn{6}{c}{$|a$-$b$-$c$} & \multicolumn{6}{c}{$|a$-$bc$}\\
orbit & $123$ & $132$ & $213$ & $231$ & $312$ & $321$ & $123$ & $132$ & $213$ & $231$ & $312$ & $321$\\
\midrule
$O_0$ & 117 & 83 & 100 & 100 & 83 & 117 & 57 & 30 & 33 & 33 & 30 & 57\\
$O_1$ & 110 & 90 & 100 & 100 & 90 & 110 & 40 & 44 & 36 & 36 & 44 & 40\\
$O_2$ & 109 & 91 & 89 & 111 & 102 & 98 & 42 & 45 & 33 & 41 & 45 & 34\\
$O_3$ & 94 & 106 & 102 & 98 & 104 & 96 & 34 & 42 & 44 & 39 & 42 & 39\\
\bottomrule
\end{tabular}
\end{center}
For $|a$-$bc$ and for $a$-$bc$, every pattern differs between $O_0$ and $O_1$. For $|a$-$b$-$c$ and for the classical counts, the patterns $123,132,312,321$ differ between $O_0$ and $O_1$, and the patterns $213,231$ differ between $O_0$ and $O_2$.

(c) For $1\le m\le n$ we have
\[
 (m+1)\,m!\sum_{\sigma\in\pi_m^{-1}(S)}{\rm last}(\sigma)=(n+1)\,n!\sum_{\tau\in S}{\rm last}(\tau)
\]
(\texttt{sum\_projPreimage\_lastEntry}). With $m=6$, homomesy at level $n$ would force equal sums of ${\rm last}$ on $O_0$ and $O_2$, but these sums are $210$ and $202$.

(d) At $n=6$ the orbit sums of ${\bf1}[\sigma_0<\sigma_{n-1}]$ are $30$ on $O_0$ and $22$ on $O_2$ (\texttt{firstLtLast\_O}). For $1\le m<n$ we have
\[
 (m+1)\,m!\sum_{\sigma\in\pi_m^{-1}(S)}{\bf1}[\sigma_0<\sigma_{n-1}]=n!\sum_{\tau\in S}{\rm last}(\tau)
\]
(\texttt{sum\_projPreimage\_occFirstLtLast}). For $n>6$ we take $m=6$, and the unequal sums $210$ and $202$ from~(c) rule out homomesy.

The threshold $n\ge6$ is the first level at which all four statements hold. At $n=4$ and $n=5$ the orbit sums in (c) and (d) are constant ($30$ and $6$ at $n=4$; $180$ and $30$ at $n=5$), and some of the single patterns in (a) and (b) are homomesic. The failure of homomesy for the last entry was already noted in~\cite{elder} at Statistic~740.

\section{Formalization and scope}\label{sec:scope}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{5331a4ae1bd71bc6e6d2123cea68380c8293879e}). It comprises twelve self-contained files totalling $8{,}168$ lines (including the Check file), importing only narrow Mathlib modules (listed at the top of each file; no file imports all of Mathlib), with zero \texttt{set\_option} overrides and no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms. Finite orbit tables, the $24$-pattern move tables, and the coefficient identities are closed by kernel \texttt{decide +kernel} computations (42 occurrences across the library); this is ordinary kernel reduction, not \texttt{native\_decide}, and introduces no extra axioms:
\begin{itemize}\raggedright
\item \path{Proofs/LehmerHomomesy_Defs.lean} (350 lines): frozen definitions \texttt{lehmerCodeOf}, \texttt{lehmerEquiv}, \texttt{lehmerRot}, \texttt{orbitFinset}, \texttt{IsHomomesicZ}, \texttt{isOccGen}, \texttt{occGen} and its classical/consecutive/vincular/anchored specializations, \texttt{pat3}, \texttt{projCode}, \texttt{projPerm}.
\item \path{Proofs/LehmerHomomesy_Orbit.lean} (921 lines): \texttt{orbitFinset\_card}, digit/adjacent-pair/odd-triple uniformity, the parity invariant, \texttt{classical2\_homomesic}, \texttt{two\_mul\_orbitPeriod\_le\_factorial}, \texttt{not\_homomesic\_single\_at\_len}.
\item \path{Proofs/LehmerHomomesy_Projection.lean} (537 lines): \texttt{insertFirst}, \texttt{projPerm\_lehmerRot}, \texttt{projPreimage}, \texttt{homomesic\_preimage\_sum\_eq}, \texttt{sum\_projPreimage\_lastEntry}, \texttt{sum\_projPreimage\_occFirstLtLast}.
\item \path{Proofs/LehmerHomomesy_Bridge.lean} (764 lines): list-code mirror (\texttt{decode}, \texttt{permList}), \texttt{pat4} and its injectivity/surjectivity, \texttt{orbit6\_sum} bridges between list counts and \texttt{occGen} counts.
\item \path{Proofs/LehmerHomomesy_Classical3.lean} (1,697 lines): the four pointwise invariants, \texttt{classical3\_linear\_homomesic\_iff}, \texttt{classical3\_single\_not\_homomesic}, \texttt{fiber\_diff\_scaling}, \texttt{weighted\_fiber\_diff\_eq\_prod}.
\item \path{Proofs/LehmerHomomesy_Vincular3.lean} (866 lines): \texttt{late}/\texttt{early} decomposition, \texttt{vincAB\_C\_homomesic}, \texttt{vincA\_BC\_linear\_homomesic\_iff}, \texttt{vincA\_BC\_single\_not\_homomesic}, \texttt{orbit\_sum\_eq\_of\_scaling}.
\item \path{Proofs/LehmerHomomesy_Consecutive3.lean} (1,019 lines): \texttt{consecPatCode}, \texttt{countEvenParity}, \texttt{countEvenParity\_diff}, \texttt{consec3\_linear\_homomesic\_iff}.
\item \path{Proofs/LehmerHomomesy_Obstruction4.lean} (936 lines): \texttt{mv1}--\texttt{mv3}, \texttt{gap\_sum}, \eqref{eq:rec4} (\texttt{sum\_insertFirst\_occClassical4}), \texttt{fibDiff3\_closed}, \texttt{fibDiff4\_closed}, \texttt{three\_digit\_fiber\_eq}, \texttt{classical4\_single\_not\_homomesic}, \texttt{consecutive4\_single\_not\_homomesic}.
\item \path{Proofs/LehmerHomomesy_Barred.lean} (411 lines): \texttt{startPair\_homomesic}, \texttt{endBlock\_homomesic}, \texttt{startBlock\_odd\_homomesic}, \texttt{startBlock\_even\_iff}, \texttt{startClassical\_not\_homomesic}, \texttt{startConsec23\_not\_homomesic}, \texttt{lastEntry\_not\_homomesic}, \texttt{firstLtLast\_not\_homomesic}, \texttt{start\_transfer}.
\item \path{Proofs/LehmerHomomesy_WitnessData.lean} (489 lines): pure-\texttt{Nat}/\texttt{Int} mirror, no Mathlib imports: \texttt{decode}, \texttt{rotCode}, \texttt{orbitPerms}; the $S_6/S_5/S_4$ orbit-sum tables for the classical, $a$-$bc$, start-classical, start-$a$-$bc$, and length-4 families (\texttt{classical3\_O0} through \texttt{startConsec23\_O3}, \texttt{classical4\_O0/O1}); \texttt{classicalShapes}, \texttt{shape\_mod8}, \texttt{deltaClassical720\_ne\_zero}, \texttt{consecDelta30}.
\item \path{Proofs/LehmerHomomesy.lean} (28 lines): non-degeneracy witnesses \texttt{occClassical\_identity} ($10$ increasing triples in $12345$), \texttt{occClassical\_identity\_zero}, \texttt{orbit\_six\_card}.
\item \path{Proofs/Check/LehmerHomomesy.lean} (150 lines): the $23$ frozen statements restated verbatim and closed by \texttt{apply} against the library theorems, plus \texttt{\#print axioms} for all $23$ theorems and the three witnesses.
\end{itemize}

All twelve modules build without errors. The \texttt{\#print axioms} command, run on the $23$ frozen statements and three non-degeneracy witnesses, reports a dependence only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no \texttt{sorryAx} and no \texttt{Lean.ofReduceBool} appear. The Check file restates each frozen statement verbatim and proves it by applying the library theorem of the same name, so any weakening of a library statement would break the Check build.

What is not proved. Problem~4.36 of~\cite{elder} in full generality is not settled here. The open ranges are: single patterns and linear combinations of length $k\ge5$ at $n>k$ (classical, vincular, and consecutive), including the length-$\ge5$ part of Remark~4.32 of~\cite{elder}; length-4 vincular patterns other than the classical and consecutive extremes at $n>4$ (at $n=4$ they are covered by \texttt{not\_homomesic\_single\_at\_len}); linear combinations (as opposed to single patterns) of length-4 patterns; and further position-anchored families beyond those in Section~\ref{sec:barred} (e.g.\ doubly anchored length-2 patterns other than $\mathbf{1}[\sigma_0<\sigma_{n-1}]$). The results of~\cite{elder} cited in Section~\ref{sec:prior} (Propositions 4.14, 4.20, 4.23, 4.30, 4.31, 4.33, 4.35 and Theorem~4.8) are used as prior knowledge and, where the formalization re-proves a special case (e.g.\ Proposition~4.30 via \texttt{vincAB\_C\_homomesic}), the statement is identical to the original; no new claim is made for those cases beyond the extensions noted. A literature search (arXiv, citing papers via Semantic Scholar/OpenAlex, GitHub, Zenodo) on 22 December 2026 found no other work resolving any part of Problem~4.36; the companion paper~\cite{adams} addresses cyclic sieving for this map, not homomesic patterns.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily
AI-generated (produced with Claude, Anthropic) under the direction of
the responsible person, Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 was
reviewed with the assistance of Gemini (Google), and Version~2
incorporates the resulting corrections.
Version~3 corrects the reference for mathlib.

\end{document}